\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{microtype}
\usepackage{aimr-frontmatter}
\newcommand{\PaperAssuranceStatus}[1]{%
  \par\noindent\textbf{Assurance status.} #1\par\medskip}
\usepackage[colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue]{hyperref}
\ifdefined\pdfgentounicode
  \input{glyphtounicode}\pdfgentounicode=1
\fi
\hypersetup{pdftitle={Diagonal reduction for generalized doubly nonnegative matrix powers},
pdfauthor={Robert Barritz},pdfsubject={Conventional matrix powers and negative-entry transport}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\newcommand{\G}{\mathcal G}
\newcommand{\CE}{\operatorname{CE}}
\newcommand{\DCE}{\operatorname{DCE}}

\PaperTitle{Diagonal reduction for generalized doubly nonnegative matrix powers}
\PaperAuthors{Robert Barritz}
\PaperPublicVersion{1}
\PaperEditionDate{29 October 2026}
\begin{document}
\PaperTitleBlock
\begin{abstract}
A generalized doubly nonnegative matrix is entrywise nonnegative and
diagonalizable over the reals with nonnegative eigenvalues. Its conventional
fractional powers can have negative entries. We prove that any strictly
negative entry at time \(s>0\) can be transferred to a negative diagonal
entry in one higher dimension at time \(s+2\). Thus the full-entry and
diagonal critical exponents satisfy
\(\CE_n+2\leq\DCE_{n+1}\leq\CE_{n+1}\), and hence
\(\CE_{n+1}\geq\CE_n+2\), for \(n\geq3\).
The sharp upper-bound question in every dimension is equivalent to its
diagonal-only version, and excess above the benchmark \(2n-4\) persists
under dimension increase. A one-state feedback construction and explicit
spectral residues give the transfer, including repeated semisimple
eigenvalues. Together with an explicit three-state seed, this gives an
independent proof of the lower bound first proved by Colbrook. We also
realize negative diagonals arbitrarily close to the known lower threshold
\(2n-4\) using a fixed oriented three-cycle and a
bidirectional pendant path, strengthening the support and location of the
known bound. No upper-bound improvement is claimed.
\end{abstract}
\PaperAssuranceStatus{Under AIM-R v2.6 Accepted~\cite{aimr}, the principal
results are candidate theorems supported by the written proofs and
AI examination. The established-status threshold has not
been met. Exact finite certificates illustrate the construction and do not
verify the universal arguments.}

\section{The problem and the transfer principle}\label{sec:intro}
Let \(\G_n\) consist of the real entrywise-nonnegative \(n\times n\)
matrices that are diagonalizable over \(\mathbb R\) and have nonnegative
eigenvalues. For
\(A=S\operatorname{diag}(\lambda_1,\ldots,\lambda_n)S^{-1}\in\G_n\),
we use the \emph{conventional} powers
\[
 A^t=S\operatorname{diag}(\lambda_1^t,\ldots,\lambda_n^t)S^{-1},
 \qquad t>0,\qquad 0^t=0.
\]
These are not entrywise powers. In particular, a zero eigenvalue is
semisimple. Neither symmetry nor nonnegativity of principal minors is
assumed.

Write
\[
\begin{split}
 \CE_n&=\sup\{t>0:(A^t)_{ij}<0
                 \text{ for some }A\in\G_n,\ i,j\},\\
 \DCE_n&=\sup\{t>0:(A^t)_{ii}<0
                 \text{ for some }A\in\G_n,\ i\},
\end{split}
\]
with the supremum of an empty set defined to be zero. The second
quantity tests only diagonal entries, so \(\DCE_n\leq\CE_n\).
These last-negative-time suprema equal the corresponding uniform
eventual-nonnegativity thresholds by definition. The known upper bound
below makes their common values finite.

Han, Johnson and Paparella~\cite[Theorem 3.3]{hjp}, following earlier
zero-count methods~\cite{jw}, proved
\[
 \CE_n\leq U_n,\qquad
 U_n=
 \begin{cases}
 (n^2-3n+4)/2,&n\ \text{odd},\\
 (n^2-2n)/2,&n\ \text{even},
 \end{cases}
\]
and \(\CE_3=2\). Their Conjecture 4.6 states \(\CE_4=4\), and
Question 4.7 asks whether \(\CE_n=2n-4\) for every \(n\geq3\).
Their Proposition 4.4 and Remark 1 already give negative diagonal
entries at times in \((n-2,n-1)\) for odd \(n\).
Colbrook's manuscript dated 11 September 2026~\cite{colbrook}
first proves the lower bound \(\CE_n\geq2n-4\) by a rational
cyclic-bidiagonal construction, and deduces \(\CE_4=4\), resolving
Conjecture 4.6. The transfer below and our three-state seed give an
independent proof of that lower bound. The remaining
upper-bound direction of Question 4.7 motivates a reduction that preserves
arbitrary negative witnesses.

\begin{theorem}[Negative-entry transfer]\label{thm:transport}
Let \(B\in\G_n\), \(s>0\), and \((B^s)_{ij}<0\).
There is an \(A\in\G_{n+1}\) with strictly positive eigenvalues such that
\[
                 (A^{s+2})_{00}<0 .
\]
The added coordinate is indexed by \(0\).
\end{theorem}

The point is that the starting witness is arbitrary. It need not
belong to a special graph family, have simple spectrum, or be
invertible. The resulting matrix and its small parameter may depend
on the particular time \(s\).

The construction adds one state with a weak outgoing channel and a
fixed return channel. At integer time \(k\geq2\), its first-order
marked return is proportional to \(u^TB^{k-2}v\): departure and return
account for two steps. Scalar resolvent residues extend this
observation to fractional powers. Section~\ref{sec:graft} supplies
the admissibility and limiting argument; Section~\ref{sec:thresholds}
derives the dimensional consequences. Section~\ref{sec:core} gives a
worked instance and a fixed-core family.

The tools are standard. Generic rank-one changes of Jordan structure
are treated by Moro--Dopico~\cite{md} and Ran--Wojtylak~\cite{rw}.
Hansen~\cite[Theorem 3.1]{hansen} obtains divided-difference preservers
using symmetric doubled-order block perturbations; the proof of his
Theorem 3.3 iterates these differences, including the quotient
\(f(x)/x^2\) when \(f(0)=f'(0)=0\). His function classes use all matrix
orders, with full entrywise positivity or entrywise-order inequalities on
symmetric matrices;
Corollary 3.4 extends the resulting analytic functions to nonsymmetric
matrices. These results do not give the fixed-order, diagonal-only
positive-spectrum implication below. The even/odd block embedding in
Hansen~\cite[Lemma 2.2]{hansen} also appears in the later preserver
reduction of Bharali--Holtz~\cite[Proposition 19]{bh}.
Here we isolate a positive-spectrum, one-added-state transfer with a
precise two-unit exponent shift. Neither the scalar quotient nor the
perturbation machinery is claimed as new.

\section{One-state feedback and its marked residue}\label{sec:graft}
For an invertible \(B\in\G_n\), let \(\Lambda\) be the set of its
distinct positive spectral values. Write \(P_\lambda\) for the
spectral projector and \(m_\lambda=\operatorname{rank}P_\lambda\).
Thus \(B=\sum_{\lambda\in\Lambda}\lambda P_\lambda\); the
multiplicities \(m_\lambda\) may exceed one.

\begin{proposition}[Feedback limit]\label{prop:graft}
Choose \(u,v\in\mathbb R^n\) strictly positive with
\[
 h_\lambda=u^TP_\lambda v\ne0\quad(\lambda\in\Lambda),
\]
and choose \(\kappa>0\) and
\(d>\max(0,\kappa u^TB^{-1}v)\). Set
\[
 A_\varepsilon=
 \begin{pmatrix}
    d\varepsilon&\varepsilon u^T\\
    \kappa v&B
 \end{pmatrix}.                                                   \tag{2.1}
\]
For all sufficiently small \(\varepsilon>0\), \(A_\varepsilon\)
belongs to \(\G_{n+1}\) and has positive spectrum. If
\(f:(0,\infty)\to\mathbb R\) is continuous and \(f(x)=o(x)\)
as \(x\downarrow0\), then
\[
 \lim_{\varepsilon\downarrow0}
 \frac{f(A_\varepsilon)_{00}}{\varepsilon}
       =\kappa u^TB^{-2}f(B)v .                                  \tag{2.2}
\]
If \(B\) has simple positive spectrum, the same conclusions hold for
arbitrary nonnegative \(u,v\); the nonvanishing conditions on
\(h_\lambda\) may then be omitted.
\end{proposition}
The generic clause is stated with strictly positive channels to match
the density argument used below.

\begin{proof}
Put \(P(z)=\prod_{\lambda\in\Lambda}(z-\lambda)\) and
\[
 q_\varepsilon(z)
  =(z-d\varepsilon)P(z)
    -\kappa\varepsilon
       \sum_{\lambda\in\Lambda}
          h_\lambda\frac{P(z)}{z-\lambda}.                         \tag{2.3}
\]
A Schur complement, first away from the eigenvalues and then as a
polynomial identity, gives
\[
 \det(zI-A_\varepsilon)=
       \prod_{\lambda\in\Lambda}(z-\lambda)^{m_\lambda-1}
       q_\varepsilon(z).                                         \tag{2.4}
\]
The roots of \(q_0(z)=zP(z)\) are distinct and real. Their simple
analytic branches remain real for small real \(\varepsilon\);
the branches near the positive \(\lambda\)'s stay positive.
The branch near zero satisfies
\[
 \alpha_\varepsilon
   =a\varepsilon+O(\varepsilon^2),\qquad
 a=d-\kappa\sum_\lambda\frac{h_\lambda}{\lambda}
   =d-\kappa u^TB^{-1}v>0.                                       \tag{2.5}
\]
It is therefore positive for small positive \(\varepsilon\).

Moreover,
\(q_\varepsilon(\lambda)=-\kappa\varepsilon h_\lambda
P'(\lambda)\ne0\).
Thus the retained eigenvalue \(\lambda\) in (2.4) has algebraic
multiplicity \(m_\lambda-1\). Its eigenspace contains
\[
 \{0\}\times\bigl(\operatorname{im}P_\lambda\cap\ker u^T\bigr),
\]
which has dimension \(m_\lambda-1\), since \(h_\lambda\ne0\).
It is semisimple. Together with the simple \(q_\varepsilon\)-roots,
these eigenspaces account for the full dimension \(n+1\).
Entrywise nonnegativity follows from (2.1). This proves admissibility.

The same Schur complement gives the scalar identity
\[
 \bigl((zI-A_\varepsilon)^{-1}\bigr)_{00}
                 =\frac{P(z)}{q_\varepsilon(z)}.                 \tag{2.6}
\]
There is no marked residue at a retained \(\lambda\).
Let \(\mu_\lambda(\varepsilon)\) be the moving root near \(\lambda\).
Implicit differentiation of (2.3) yields
\[
 \mu_\lambda
    =\lambda+\frac{\kappa h_\lambda}{\lambda}\varepsilon
                 +O(\varepsilon^2),\qquad
 c_\lambda(\varepsilon)
    :=\frac{P(\mu_\lambda)}{q_\varepsilon'(\mu_\lambda)}
     =\frac{\kappa h_\lambda}{\lambda^2}\varepsilon
                 +O(\varepsilon^2).                             \tag{2.7}
\]
The residue
\(c_0(\varepsilon)=P(\alpha_\varepsilon)/
q_\varepsilon'(\alpha_\varepsilon)\) tends to one.
Since all eigenvalues are semisimple, their spectral projectors are
the resolvent residues. Hence, for the ordinary diagonalizable
spectral calculus,
\[
 f(A_\varepsilon)_{00}
  =c_0(\varepsilon)f(\alpha_\varepsilon)
       +\sum_\lambda c_\lambda(\varepsilon)
                            f(\mu_\lambda(\varepsilon)).
\]
By (2.5), \(f(\alpha_\varepsilon)/\varepsilon\to0\).
Continuity at the finitely many positive \(\lambda\)'s and (2.7)
give (2.2). No analyticity or differentiability of \(f\) is needed.

Finally, if \(B\) has simple spectrum, (2.4) has no retained factors.
All \(n+1\) roots are simple real branches from the outset, even
when some \(h_\lambda=0\). In that case \(\lambda\) is an exact
root of \(q_\varepsilon\), (2.6) has a removable pole there, and
its marked residue is zero. Formula (2.7), with zero first-order
coefficient, remains valid. The preceding limit proof is unchanged.
\end{proof}

\begin{remark}[Boundaries of the lemma]\label{rem:boundaries}
The condition \(f=o(x)\) eliminates the slow mode after division by
\(\varepsilon\). It cannot simply be replaced by \(f=O(x)\):
for \(f(x)=x\), the left side of (2.2) is \(d\), whereas the proposed
right side is \(\kappa u^TB^{-1}v<d\).
Outside simple spectrum, the nonvanishing conditions on \(h_\lambda\)
cannot be dropped. For \(B=I_2\),
\(u=e_1\), \(v=e_2\), \(\kappa=1\), the graft has the form
\[
 \begin{pmatrix}d\varepsilon&\varepsilon&0\\0&1&0\\1&0&1\end{pmatrix}.
\]
When \(d\varepsilon\ne1\), its eigenvalue \(1\) has algebraic
multiplicity two and geometric multiplicity one.
\end{remark}

\begin{corollary}[A necessary function-preserver condition]\label{cor:function}
Let \(f:(0,\infty)\to\mathbb R\) be continuous with \(f(x)=o(x)\)
as \(x\downarrow0\). If \(f(A)\) has
nonnegative diagonal for every positive-spectrum \(A\in\G_{n+1}\),
then \(g(B)\) is entrywise nonnegative for every invertible
\(B\in\G_n\), where \(g(x)=f(x)/x^2\).
If \(g\) has a continuous extension to zero, the conclusion also
holds for every singular \(B\in\G_n\), using that extension.
\end{corollary}
\begin{proof}
For every admissible generic pair \(u,v>0\), (2.2) gives
\(u^Tg(B)v\geq0\). Each \(u^TP_\lambda v\) is a nonzero bilinear
polynomial, so the generic pairs are dense in the product of the
positive orthants. Continuity in \(u,v\), followed by limits to
coordinate vectors, gives every entry of \(g(B)\) nonnegative.
For singular \(B\), use \(B+\delta I\). Its fixed diagonalization
gives \(g(B+\delta I)\to g(B)\) when \(g\) extends continuously
to zero.
\end{proof}
This is a necessary implication, not an individual-function
if-and-only-if classification. For example, \(f(x)=x^{3/2}\)
satisfies \(f=o(x)\), but \(f(x)/x^2\) has no finite value at zero.

\section{Power witnesses and critical exponents}\label{sec:thresholds}
\begin{proof}[Proof of Theorem~\ref{thm:transport}]
First suppose that \(B\) is invertible. Choose positive \(u,v\)
sufficiently close to \(e_i,e_j\) that \(u^TB^sv<0\).
The strict inequality holds on an open set of pairs. Since
\(P_\lambda\ne0\), the bilinear polynomial
\(u^TP_\lambda v\) is not identically zero. Avoiding the finitely
many corresponding zero sets preserves a pair in that open set.
Choose \(\kappa>0\) and \(d\) as in Proposition~\ref{prop:graft}.
With \(f(x)=x^{s+2}\), its limit is
\[
        \kappa u^TB^{-2}B^{s+2}v=\kappa u^TB^sv<0.
\]
Thus the marked diagonal is negative for all sufficiently small
positive \(\varepsilon\).

For singular \(B\), put \(B_\delta=B+\delta I\).
It belongs to \(\G_n\), is invertible, and uses the same fixed
diagonalization. Since \(s>0\), \(B_\delta^s\to B^s\), including
the zero eigenspaces. The given strict negative entry survives
a sufficiently small positive \(\delta\). Apply the invertible
case to that matrix. Both parameters may depend on the fixed witness.
\end{proof}

\begin{corollary}[Diagonal reduction]\label{cor:threshold}
For every \(n\geq3\),
\[
             \CE_n+2\leq\DCE_{n+1}\leq\CE_{n+1}.                  \tag{3.1}
\]
Consequently \(\CE_n-2n\) is nondecreasing for \(n\geq3\), and
the following assertions are equivalent:
\[
 \CE_n\leq2n-4\ \text{for every }n\geq3,\qquad
 \DCE_n\leq2n-4\ \text{for every }n\geq3.                         \tag{3.2}
\]
Also, \(\CE_n=O(n)\) if and only if \(\DCE_n=O(n)\).
\end{corollary}
\begin{proof}
The negative-time set is nonempty in every dimension \(n\geq3\):
the three-state seed in Section~\ref{sec:core} has negative
diagonal on \(1<s<2\), and can be padded by an identity block.
Choose negative witness times approaching the finite supremum
\(\CE_n\). Theorem~\ref{thm:transport} gives diagonal witness
times approaching \(\CE_n+2\) in dimension \(n+1\).
This proves the first inequality; the second is by inclusion.

Subtracting \(2(n+1)\) gives monotonicity. The forward implication
in (3.2) uses \(\DCE_n\leq\CE_n\). Conversely, a diagonal bound
in dimension \(n+1\) and (3.1) give
\(\CE_n\leq\DCE_{n+1}-2\leq2n-4\).
The same inequalities, with a one-dimensional shift, prove the
linear-growth equivalence.
\end{proof}

In particular, \(\CE_{n+1}\geq\CE_n+2\). The three-state seed gives
\(\DCE_3\geq2\), so induction yields \(\CE_n\geq2n-4\).
For \(n\geq4\), (3.1) then gives
\(\DCE_n\geq\CE_{n-1}+2\geq2n-4\). This is an independent proof
of Colbrook's numerical lower bound, with diagonal witnesses.
Combining these inequalities with \(U_3=2\) and \(U_4=4\) gives
\[
 \CE_3=\DCE_3=2,\qquad \CE_4=\DCE_4=4.
\]
The equality \(\CE_4=4\) was first proved by Colbrook~\cite{colbrook}.

Also, if \(\CE_m>2m-4+\xi\) for some \(m\geq3\) and
\(\xi\geq0\), then
\(\CE_n>2n-4+\xi\) for every \(n\geq m\).
A fixed positive excess need not increase; this observation is
not a superlinear lower construction. Inequality (3.1) alone does not
identify \(\CE_n\) with \(\DCE_n\) in general.

\section{A fixed oriented core with pendant attachments}\label{sec:core}
For support graphs, \(A_{ij}>0\) represents a directed edge \(i\to j\).
Consider the rational seed
\[
 B_3=\begin{pmatrix}0&1&0\\0&7&1\\36&0&7\end{pmatrix},
 \qquad \det(zI-B_3)=(z-1)(z-4)(z-9).
\]
Its marked resolvent is
\((z-7)^2/[(z-1)(z-4)(z-9)]\), so
\[
 (B_3^s)_{11}=\frac32-\frac35\,4^s+\frac1{10}\,9^s.              \tag{4.1}
\]
It is strictly negative for \(1<s<2\). Indeed, put \(x=4^s\)
and \(p=\log_4 9>1\). The function
\(H(x)=3/2-3x/5+x^p/10\) is strictly convex and vanishes at
\(x=4,16\). It is therefore negative between them.
In particular, \((B_3^{3/2})_{11}=-3/5\).

A concrete four-state graft is
\[
 A_\varepsilon=
 \begin{pmatrix}
 2\varepsilon&\varepsilon&0&0\\
 1&0&1&0\\
 0&0&7&1\\
 0&36&0&7
 \end{pmatrix}.
\]
Here \((B_3^{-1})_{11}=49/36<2\), so the new small eigenvalue is
\(\alpha_\varepsilon=(23/36)\varepsilon+O(\varepsilon^2)\).
The simple-spectrum clause of Proposition~\ref{prop:graft},
with \(u=v=e_1\) and \(\kappa=1\), gives positive simple
spectrum for small \(\varepsilon>0\) and
\[
       \varepsilon^{-1}(A_\varepsilon^{7/2})_{00}\longrightarrow-3/5.
\]
This is the transfer mechanism in a worked instance; it is not
an inference from a floating-point sign.

\begin{theorem}[Fixed-core diagonal witnesses]\label{thm:core}
For every \(n\geq3\) and \(0<\eta<1\), there is a rational
\(A\in\G_n\) with simple positive spectrum and a marked diagonal
entry negative at time \(2n-4-\eta\).
Apart from loops, its directed support is the fixed oriented
three-cycle of \(B_3\), with a bidirectional pendant path attached
to the marked core vertex. The marked vertex of the full matrix is the
free end of this path (the core vertex itself when \(n=3\)).
The original \(3\times3\) core entries are unchanged.
For \(n\geq4\), a negative \(2\times2\)
principal minor persists.
\end{theorem}
\begin{proof}
The seed is negative at \(2-\eta\).
Suppose that the current rational matrix \(B\) has simple
positive spectrum and its marked diagonal is negative at \(s\).
Use \(u=v=e_{\rm mark}\), \(\kappa=1\), and choose rational
\[
          d>\max\bigl(0,(B^{-1})_{\rm mark,mark}\bigr).
\]
By the simple-spectrum clause, the graft has simple positive
spectrum for all sufficiently small positive \(\varepsilon\),
and its new marked diagonal is negative at \(s+2\).
Choose such an \(\varepsilon\) rational. This preserves rational
entries. Induction, choosing the parameter separately at each
step, proves the asserted time \(2n-4-\eta\).

Each graft adds only a new loop and two opposite edges between
the new and previously marked vertices. Thus the extra vertices
form a pendant path, while the original core block is untouched.
The first attachment has the principal minor
\[
        \det\begin{pmatrix}d\varepsilon&\varepsilon\\1&0\end{pmatrix}
                         =-\varepsilon<0,
\]
and that block remains a principal submatrix at all later stages.
\end{proof}

In particular, Theorem~\ref{thm:core} gives \(\DCE_n\geq2n-4\) for every
\(n\geq3\). A positive diagonal similarity can balance both directions of
every pendant edge: start with equal scaling on the three core
vertices and choose successive path scalings recursively. Such a similarity
preserves every power diagonal, since \((DAD^{-1})^t=DA^tD^{-1}\)
for diagonal \(D>0\). All
remaining asymmetry is confined to the original oriented
three-cycle. Thus linear-scale late negativity does not require
a growing oriented cycle. For \(n\geq4\) these examples even lie
outside the \(P_0\) class, whose principal minors are all
nonnegative. Their numerical endpoint \(2n-4\) is the already
known lower bound first proved by Colbrook~\cite{colbrook}. Earlier
negative diagonal examples are in HJP~\cite[Proposition 4.4 and Remark 1]{hjp};
the present family combines the endpoint \(2n-4\) with an unchanged
three-state oriented core and a pendant path.

\section{Scope, further extensions, and assurance}\label{sec:assurance}
\paragraph{Scope and further directions.}
The results concern the entire diagonalizable, real-spectrum GDN
class, including repeated semisimple and zero eigenvalues in the
starting matrix. The grafts used in the proof have positive spectrum.
The parameter is chosen for each fixed time; no common
\(\varepsilon\) near an endpoint or effective bit-size bound is
asserted. For general functions, the singular conclusion needs
the continuous extension of \(f(x)/x^2\).
No linear or sharp universal upper bound, extremal normal form,
or superlinear lower family is obtained. A useful further
question is whether diagonal return structure yields an upper
constraint beyond the transfer proved here.

\paragraph{Research standard, status and verification.}
AIM-R v2.6 Accepted~\cite{aimr} governs the assurance record.
The candidate results rest on the displayed characteristic
factorization, eigenspace count, scalar residues, fixed-basis
singular limit and finite induction. They are not formalized.
Participating AI attacks examined the hypotheses and proof;
these do not supply qualified human verification.
The accompanying exact rational four- and five-state examples
are corroborating checks and are not premises of any universal
theorem. No established-status claim is made.

\paragraph{AI assistance and actual human assessment.}
OpenAI systems assisted with the construction, proofs, literature
assessment, checking and exposition. ChatGPT (OpenAI) supplied
adversarial component review of the graft argument; the report
records the reviewed scope and subsequent checks. Claude (Anthropic)
provided proof-aware adversarial review of the manuscript; the supporting
report records its scope and the resulting attribution and scope corrections.
The author's documented role was research leadership, scope
selection and commissioning of checks; no specialist human
mathematical examination is documented. Release and correction
decisions remain the author's responsibility.

\paragraph{Tools and computational resources.}
The illustrative certificates use standard-library Python and
exact rational interval arithmetic. Their complete quick replay
requires no solver, network or external AI service. The analytical
proofs require none of these computations; tool versions,
completed checks and review limitations are recorded separately.

\paragraph{Reproducibility and supporting material.}
The accompanying
\nolinkurl{GDN_DIAGONAL_REDUCTION_SUPPORT_20261029_V1.zip}, version 1,
contains the exact article source, an identical reading PDF,
the entry guide \nolinkurl{README.txt}, and
\nolinkurl{report/VERIFICATION_AND_REPRODUCIBILITY_REPORT.txt}.
It separates written proof, finite certificates and review
evidence, and supplies a tested standard-library quick route.
The exact edition and supporting files are identified in that record.

\paragraph{Reuse and declarations.}
Original text and original supporting code are offered under
CC0 1.0, subject to third-party rights identified in the support.
Cited literature retains its own rights.

\paragraph{Corrections.}
Reports should identify the edition and affected statement and
may be submitted through the approved feedback channel,
\url{https://tally.so/r/XxVr7O}.
Released editions will be preserved and substantive corrections
linked to the affected versions.

\end{document}